\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=26mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr,xcolor,enumitem,booktabs}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={The GHZ repetition rate and Shin's sum-difference conjecture: equivalent forms of two open problems},
pdfauthor={Mack Grenfell},
pdfsubject={Parallel repetition of the GHZ game, sum-difference exponents, finite fields},
linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex plus -1ex minus -.2ex}
{1.35ex plus .2ex}{\normalfont\large\bfseries\color{coal}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-2.3ex plus -.7ex minus -.1ex}
{1ex plus .15ex}{\normalfont\normalsize\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{paper}{7pt}{7pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\newtheoremstyle{plainer}{7pt}{7pt}{}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{plainer}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\Ex}{\mathbf E}
\newcommand{\eps}{\varepsilon}
\newcommand{\SD}{\operatorname{SD}}
\newcommand{\Exc}{\mathcal E}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{22}{26}\selectfont\bfseries The GHZ repetition rate and\\Shin's sum--difference conjecture\par}
\vspace{4pt}
{\large\itshape\color{slate}Equivalent forms of two open problems\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 28 December 2026}\par}
\endgroup\vspace{11pt}
\noindent
\begingroup\small\textbf{Abstract.}
Let $\rho$ be the exponential rate of the classical value of the $n$-fold repeated GHZ game. Chandler and Zong proved $\rho\ge\sqrt3/2$. Shin conjectured the exact value of the sum--difference exponent for three inputs $x$, $y$, $x+y$ and any further rational slope; for the output $x-y$ the value is $b=\log_412$, and this case would imply $\rho=\sqrt3/2$. Both questions are open, and we do not settle either. We give equivalent forms. (1)~Bounds on $\rho$ are the same as a linear entropy inequality for arbitrary zero-sum laws on powers of $\Z/4\Z$. (2)~The conjecture for $x-y$ is equivalent to a weighted count of differences in powers of $\Z/4\Z$ in which two of the three parity restrictions of the GHZ game are kept and the third is dropped. (3)~For each slope the conjecture is equivalent to a covering problem over one fixed finite field. For $x-y$ it says that every subset of $\F_5^m$ containing a three-term progression with each possible step has at least $5^{m/b}$ elements. We prove this bound for $m\le11$, construct sets within a polynomial factor of it for all $m$, and prove the entropy inequality behind the conjecture on abelian groups of order at most five. Statement (1) and the finite combinatorial parts of (2) and (3) are checked in Lean.\par\endgroup

\section{Introduction}\label{intro}

\subsection{Two problems}

In the GHZ game three players receive bits $x,y,z$, uniformly distributed on the four triples with $x+y+z=0$ in $\F_2$. They answer with bits and win if the sum of the answers is $x\lor y\lor z=x\lor y$. In the $n$-fold repetition the questions are independent uniform $x,y\in\F_2^n$ and $z=x+y$. The players answer $f(x),g(y),h(z)\in\F_2^n$, and they win if
\[
 f(x)+g(y)+h(z)=x\lor y
\]
in every coordinate. Shared randomness does not help. Let $W_n$ be the largest number of pairs $(x,y)$ won by a deterministic strategy, and $W_0=1$. Playing two strategies side by side gives $W_{m+n}\ge W_mW_n$. With logarithms to base $2$, as always in this paper, we put
\[
 \theta_*=\sup_{n\ge1}\frac{\log W_n}n,\qquad \rho=\lim_{n\to\infty}(W_n/4^n)^{1/n}=2^{\theta_*-2}.
\]
Braverman, Khot and Minzer \cite{BKM} proved that $\rho<1$. Chandler \cite{ChandlerGHZ} and Zong \cite{Zong} proved $\rho\ge\sqrt3/2$. In terms of
\[
 b=\log_412=1.7924\ldots,\qquad c=2-b=\log(2/\sqrt3)=0.2075\ldots
\]
this says $\theta_*\ge b$, and the first open problem is whether $\rho=\sqrt3/2$, that is, whether
\begin{equation}\label{A}
 W_n^2\le12^n\qquad\text{for all }n .
\end{equation}

The second problem comes from the arithmetic approach to the Kakeya problem \cite{KT}. Let $u,v$ be coprime integers with $uv(u-v)\ne0$. For real pairs $(X,Y)$ put
\[
 V_1=X,\quad V_2=Y,\quad V_3=X+Y,\qquad D=uX+vY .
\]
Let $\SD(u,v)$ be the least $s$ with $|D(E)|\le\max_i|V_i(E)|^s$ for all finite nonempty $E\subset\R^2$. In the usual notation this is $\SD(\{0,1,\infty\};v/u)$. With $Q=u^2-uv+v^2$ put
\begin{equation}\label{sigma}
 \sigma=2-\frac{\log(4/3)}{\log Q+\log(4/3)} .
\end{equation}
Shin \cite[Theorem~1.1]{Shin} proved $\SD(u,v)\ge\sigma$ with discrete Gaussians and conjectured equality \cite[Conjecture~4.3]{Shin}. Equality is not known for any $(u,v)$. For the classical output $D=X-Y$ we have $Q=3$ and $\sigma=b$. In this case the lower bound was also proved by Chandler \cite{ChandlerLower} and Zong \cite{Zong}, and it is known that $\SD(1,-1)=b$ implies \eqref{A} (see Proposition~\ref{three} and the remarks after it).

\subsection{Results}

We do not decide either question. We show that they are equivalent to other statements, and prove some cases of these.

For the game, write $G_m=(\Z/4\Z)^m$. The \emph{parity} of $x\in G_m$ is its reduction $\bar x\in\F_2^m$. A \emph{zero-sum law} on $G_m$ is the law of a random triple with $X_1+X_2+X_3=0$. Put
\[
 J=H(X_1,X_2),\qquad P=\tfrac13\sum_iH(\bar X_i),\qquad A=\tfrac13\sum_iH(X_i\mid\bar X_i).
\]

\begin{thm}\label{rate}
Let $0\le\theta\le2$. Then $W_n\le2^{\theta n}$ for all $n$ if and only if
\begin{equation}\label{info}
 J\le\theta P+(4-\theta)A
\end{equation}
for every $m$ and every zero-sum law on $G_m$. Hence the largest $\gamma$ with $2(P+A)-J\ge\gamma(P-A)$ for all these laws is $-\log\rho$.
\end{thm}

A winning strategy corresponds to a zero-sum law in which $X_i$ is determined by its parity, so that $A=0$. The point of the theorem is that arbitrary laws give the same rate, if $A$ enters with the coefficient $4-\theta$. In particular \eqref{A} is equivalent to \eqref{info} with $\theta=b$.

For the second problem we call $A\subseteq G_m$ a \emph{section} if different elements of $A$ have different parities. Let $w=b-\frac43$.

\begin{thm}\label{two}
The following are equivalent.
\begin{enumerate}
\item $\SD(1,-1)=b$.
\item For all $m$, all sections $A,B\subseteq G_m$ and all $C\subseteq G_m$,
\begin{equation}\label{twosec}
 \bigl|\{x-y:\ x\in A,\ y\in B,\ x+y\in C\}\bigr|\le(|A||B|)^{2/3}|C|^{w}.
\end{equation}
\end{enumerate}
The same holds if $\Z/4\Z$ is replaced by $\Z/2^r\Z$, for any fixed $r\ge2$.
\end{thm}

With a third section the corresponding count is equivalent to the game (Proposition~\ref{three}). So the two problems differ by one parity restriction. We do not know whether \eqref{A} implies $\SD(1,-1)=b$.

For a prime $p$ let $M_p(m)$ be the smallest size of a set $B\subseteq\F_p^m$ with
\[
 \{ux+vy:\ x,\,y,\,x+y\in B\}=\F_p^m .
\]

\begin{thm}\label{field}
Let $u,v$ be coprime integers with $uv(u-v)\ne0$, and fix one prime $p>2Q/\sqrt3$. The limit $\ell=\lim_{m\to\infty}\log M_p(m)/(m\log p)$ exists and $\ell\le1/\sigma$. The following are equivalent.
\begin{enumerate}
\item $\SD(u,v)=\sigma$.
\item $M_p(m)\ge p^{m/\sigma}$ for all $m\ge1$.
\item $\ell=1/\sigma$.
\end{enumerate}
\end{thm}

For $D=X-Y$ we can take $p=5$. Let $A_m$ be the smallest size of a set $K\subseteq\F_5^m$ which contains, for each $d\in\F_5^m$, a progression $z-d,z,z+d$. Let $L_m$ be the smallest size of a set which has at least three points on some line in each direction.

\begin{cor}\label{lines}
Each of the following is equivalent to $\SD(1,-1)=b$, and implies $\rho=\sqrt3/2$:
\[
 A_m\ge5^{m/b}\ \text{ for all }m\ge1;\qquad\qquad L_m\ge\bigl((5^m+1)/2\bigr)^{1/b}\ \text{ for all }m\ge1 .
\]
\end{cor}

We can prove the following about these quantities.

\begin{thm}\label{partial}
\begin{enumerate}
\item A set of $h\le20\,000$ points in $\F_5^m$, for any $m$, contains three-term progressions with at most $h^{95/53}$ different steps. Since $95/53<b$, both bounds in Corollary~\ref{lines} hold for $m\le11$.
\item If $p>2Q/\sqrt3$ is a fixed prime, then $M_p(m)\le C\,m^{1+1/(2\sigma)}\,p^{m/\sigma}$ with $C=C(u,v,p)$. In particular $A_m=O(m^{1+1/(2b)}5^{m/b})$.
\end{enumerate}
\end{thm}

By a theorem of Stone, quoted as Proposition~\ref{stone} below, $\SD(1,-1)=b$ is also equivalent to the entropy inequality
\begin{equation}\label{shinineq}
 (b-1)H(X,Y)+(2-b)H(X-Y)\le\tfrac23H(X)+\tfrac23H(Y)+(b-\tfrac43)H(X+Y)
\end{equation}
for all finitely supported laws on pairs in abelian groups. We prove it for small groups, in a slightly stronger form.

\begin{thm}\label{small}
For every law of $(X,Y)$ on an abelian group of order at most five,
\begin{equation}\label{small-ineq}
 19H(X,Y)+5H(X-Y)\le16H(X)+16H(Y)+11H(X+Y).
\end{equation}
This implies \eqref{shinineq} on these groups. Equality holds in \eqref{shinineq} if and only if $X,Y$ are independent and uniform on cosets of the same subgroup. Inequality \eqref{small-ineq} fails on $\Z/8\Z$ and on $\Z$, for a law with $14$ atoms which satisfies \eqref{shinineq} strictly.
\end{thm}

With $\Delta=\frac23(H(X)+H(Y)+H(X+Y))-H(X,Y)$ the inequalities \eqref{shinineq} and \eqref{small-ineq} say that $\Delta$ is at least $c$ times, respectively $\frac5{24}$ times, $H(X+Y)+H(X-Y)-H(X,Y)$. The proof of \eqref{small-ineq} for the cyclic groups of orders three, four and five uses a computer, with integer arithmetic.

\subsection{Earlier work and what is new}

\emph{The game.} The reformulation with fourth roots of unity and parities is due to Braverman, Khot and Minzer \cite{BKM}. A common linear hash for the three colours, with two prescribed values, is used by Chandler \cite[Appendix~A]{ChandlerGHZ} and by Zong \cite[Lemma~2]{Zong}. Chandler derives from it a lower bound for $\rho$ in terms of the entropies of integer-valued laws. In Section~\ref{game} we use two maps, one of which serves both to separate letters of equal parity and to shorten the parities. This is what produces the coefficient $4-\theta$. The equivalence in Theorem~\ref{rate} is new as far as we know. The best published upper bound that we know for all abelian groups, by Farnamfar \cite{Farnamfar}, gives $\theta_*\le1.82642$, hence $\rho\le0.8867$ and \eqref{info} with $\theta=1.82642$. Slightly smaller values have been announced \cite{Catalogue}.

\emph{The weighted inequality.} That the exponent for $X-Y$ is governed by \eqref{shinineq}, with these weights, and that it can be tested on all abelian groups or on all cyclic groups $\Z/2^k\Z$, is due to Chandler \cite[\S\S2--3]{ChandlerSD}. The same manuscript proves \eqref{shinineq} for groups of exponent two and points out $\Z/4\Z$ as the next case. The weights for general $(u,v)$, and the equivalence of $\SD(u,v)=\sigma$ with one inequality with fixed weights on $\Z$, or on all finite abelian groups, are due to Stone \cite[Theorem~1]{Stone}; see also \cite[Proposition~1.13]{ChandlerLower}. Pohoata and Zakharov \cite{PZ} studied such reformulations in general. We quote Stone's theorem and include a proof, because its ingredients are needed again.

\emph{All targets.} Green and Ruzsa \cite[Proposition~2.1 and \S6]{GR} showed for the arithmetic Kakeya problem how to pass from many steps to all steps, using random projections and translates. Combined with the transfer to abelian groups this gives a version of Theorem~\ref{field} for cyclic groups whose order tends to infinity, and Stone's criterion also uses primes of unbounded size. New in Theorem~\ref{field}, as far as we know, is that one fixed prime suffices. New in Theorem~\ref{two} is that sizes of sets in powers of $\Z/4\Z$ suffice and that two of the parity restrictions can be imposed. Sets with many points on a line in each direction are studied in connection with the finite field Furstenberg problem \cite{EE,DDL}, usually for a fixed dimension and a growing field.

\emph{The construction} in Theorem~\ref{partial} uses the sampling by one linear form of Dominik~M.~B. \cite[Lemma~2]{Dominik} and Zong \cite[\S\S3--4]{Zong}, and a complementary form that occurs, up to a factor, in \cite[\S6]{Astra}. New is the control of the residues modulo $p$. In our paper \cite{Finite} there are similar sets of integers.

\emph{Related results.} For large $Q$ it is known that $2-\SD(u,v)$ agrees with $2-\sigma$ to first order \cite{Three}. That gives no information about a fixed $(u,v)$.

We searched for earlier proofs of the statements called new here and found none, but several of the sources are recent and unrefereed, and such a search can miss things.

\subsection{Conventions}

Laws are finitely supported. $H$ is Shannon entropy to base $2$. For a set $E$ of pairs and a function $V$ on pairs, $V(E)$ is the image. A linear form is applied to pairs of vectors coordinatewise, and $V\bmod k$ is its reduction. In $o(N)$ and $O(\cdot)$ everything but the indicated variable is fixed.

\section{The game and zero-sum laws}\label{game}

\paragraph{Encoding.}
Lift bits to $\{0,1\}$, and encode the first player's question and answer by $x+2f(x)\in G_n$, and similarly for the others. For $z=x+y$ in $\F_2^n$ the lifts satisfy $x+y+z=2(x\lor y)$ in $\Z^n$. So the three codes sum to zero in $G_n$ exactly when the answers win. The codes of one player form a section. Conversely, let $S_1,S_2,S_3\subseteq G_n$ be sections. Then a zero-sum triple in $S_1\times S_2\times S_3$ has parities $x,y,x+y$, and the sections can be extended to strategies by choosing the other answers arbitrarily. The triple is determined by $(x,y)$. Hence $W_n$ is the largest number of zero-sum triples in a product of three sections of $G_n$.

We call the three positions in a triple \emph{colours}, and the elements of $G_m$ \emph{letters}.

\begin{lem}\label{pack}
Let $E$ be a set of zero-sum triples in $G_m$. Suppose that in each colour at most $B$ parities occur, and at most $K$ letters of each parity. If $12K\le2^k$ and $12B\le2^{k+l}$, then
\[
 |E|\le2\cdot16^k\,W_l .
\]
\end{lem}
\begin{proof}
Let $F:G_m\to G_k$ and $L:G_m\to G_l$ be given by independent uniform random matrices over $\Z/4\Z$. We use the same maps for all colours. Fix a triple in $E$ and its letter $x$ in one colour. Consider the other letters $x'$ which occur in $E$ in this colour.

If $\bar x'=\bar x$, then $x'-x=2y$ with $\bar y\ne0$, and $F(x')=F(x)$ has probability $2^{-k}$. If $\bar x'\ne\bar x$, then the event that $\overline{F(x')}=\overline{F(x)}$ and $\overline{L(x')}=\overline{L(x)}$ depends only on $\bar x'$, and has probability $2^{-(k+l)}$. So the probability that one of these events occurs for some $x'$ is at most $K2^{-k}+B2^{-(k+l)}\le\frac16$. Call the triple good if none occurs in any of the three colours. This has probability at least $\frac12$. Fix $F,L$ for which at least $|E|/2$ triples are good. The values of $F$ in the first two colours take at most $16^k$ values, and they determine the value in the third. So there is a set $E'$ of at least $|E|/(2\cdot16^k)$ good triples on which $F$ is constant in each colour.

Let $x,x'$ be letters of one colour in $E'$ with $\overline{L(x)}=\overline{L(x')}$. Since $F(x)=F(x')$, goodness excludes $\bar x\ne\bar x'$, and then it excludes $x\ne x'$. So the letters $L(x)$ in each colour form a section of $G_l$, and $L$ is injective on the letters in $E'$ of each colour. Applying $L$ to $E'$ gives $|E'|$ zero-sum triples in a product of three sections. Hence $|E'|\le W_l$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rate}]
Suppose that $W_n\le2^{\theta n}$ for all $n$. Given a zero-sum law, take three independent copies and permute the colours cyclically in the second and the third. This is a zero-sum law on $G_{3m}$ in which every $\bar X_i$ has entropy $3P$, every $X_i$ has entropy $3(P+A)$, and $J$ is replaced by $3J$. So we may assume that $H(\bar X_i)=P$ and $H(X_i\mid\bar X_i)=A$ for all $i$. If $P\le A$, then $J\le H(X_1)+H(X_2)=2P+2A\le\theta P+(4-\theta)A$.

Let $P>A$ and $\eps>0$. Take $N$ independent copies. Consider the information $-\log\Pr(U=\cdot)$ of the seven variables $U=(X_1,X_2,X_3)$, $X_i$, $\bar X_i$. By Chebyshev's inequality, for large $N$ the set $E$ of triples at which all seven differ from their means by at most $\eps N$ has probability at least $\frac12$. Hence
\[
 |E|\ge\tfrac12\,2^{N(J-\eps)} .
\]
In each colour at most $B=2^{N(P+\eps)}$ parities occur in $E$. If the letter $x$ occurs in $E$, then $\Pr(X_i=x)/\Pr(\bar X_i=\bar x)\ge2^{-N(A+2\eps)}$. So at most $K=2^{N(A+2\eps)}$ letters of each parity occur. We apply Lemma~\ref{pack} with
\[
 k=\lceil N(A+2\eps)\rceil+4,\qquad l=\lceil N(P-A)\rceil ,
\]
and get $N(J-\eps)-1\le1+4k+\theta l$. Divide by $N$, let $N\to\infty$ and then $\eps\to0$. This gives $J\le4A+\theta(P-A)$.

Conversely, assume \eqref{info} and take the uniform law on the $W_n$ zero-sum triples of an optimal strategy. Here $J=\log W_n$, $A=0$ and $P\le n$, so $\log W_n\le\theta n$.

For the last statement note that \eqref{info} is $2(P+A)-J\ge(2-\theta)(P-A)$. It holds for $\theta=\theta_*$ and fails for $\theta<\theta_*$, and $2-\theta_*=-\log\rho$.
\end{proof}

There is also a version for finite sets, without error terms.

\begin{cor}\label{finite}
Let $0\le\theta\le2$. Then $W_n\le2^{\theta n}$ for all $n$ if and only if $|E|\le16^k2^{\theta l}$ for all $m,k,l$ and all sets $E$ of zero-sum triples in $G_m$ with at most $2^{k+l}$ parities in each colour and at most $2^k$ letters of each parity.
\end{cor}
\begin{proof}
For the ``if'' part take $k=0$, $l=m=n$ and the triples of an optimal strategy. For the converse apply Lemma~\ref{pack} to the $N$-th power $E^N$, with $Nk+4$ and $Nl$ in place of $k$ and $l$. This gives $|E|^N\le2\cdot16^{Nk+4}\,2^{\theta Nl}$. Take $N$-th roots and let $N\to\infty$.
\end{proof}

\begin{prop}\label{three}
Let $0\le\theta\le2$. Then $W_n\le2^{\theta n}$ for all $n$ if and only if
\begin{equation}\label{threesec}
 \#\{(x,y)\in A\times B:\ -(x+y)\in C\}\le(|A||B||C|)^{\theta/3}
\end{equation}
for all $m$ and all sections $A,B,C\subseteq G_m$. The differences $x-y$ of the pairs counted in \eqref{threesec} are distinct. Hence statement (ii) of Theorem~\ref{two} implies \eqref{A}.
\end{prop}
\begin{proof}
The uniform law on the zero-sum triples in $A\times B\times C$ has $A=0$ in \eqref{info}, and $P\le\frac13\log(|A||B||C|)$. So \eqref{threesec} follows from Theorem~\ref{rate}. Conversely, sections of $G_n$ have at most $2^n$ elements, and \eqref{threesec} gives $W_n\le2^{\theta n}$.

Let $(x,y)$ be a pair counted in \eqref{threesec}. The parity of $x-y$ is that of $x+y$, and determines $x+y$ since $C$ is a section. Then $2x=(x-y)+(x+y)$ determines the parity of $x$, hence $x$, hence $y$.

If (ii) holds, then the left side $T$ of \eqref{threesec} is at most $(|A||B|)^{2/3}|C|^{w}$, because $-C$ has the size of $C$. By symmetry this holds for all three roles of $C$. Multiplying the three inequalities gives $T^3\le(|A||B||C|)^{4/3+w}=(|A||B||C|)^b$, which is \eqref{threesec} for $\theta=b$.
\end{proof}

Since (ii) follows from $\SD(1,-1)=b$, this contains the known implication from Shin's conjecture to \eqref{A}, see \cite[\S4]{ChandlerGHZ}.

\section{The weighted inequality}\label{weights}

Fix coprime integers $u,v$ with $uv(u-v)\ne0$. The integer $Q=u^2-uv+v^2$ is at least $3$. Put
\[
 (d_1,d_2,d_3)=\bigl(u(u-v),\,v(v-u),\,uv\bigr),\qquad
 \lambda_i=\tfrac23(\sigma-1)+(2-\sigma)\frac{d_i}Q .
\]
We have $d_1+d_2+d_3=Q$, so $\sum\lambda_i=\sigma$. Moreover $Q+3d_i$ is $(2u-v)^2$, $(2v-u)^2$, $(u+v)^2$ for $i=1,2,3$. Hence $d_i\ge-Q/3$ and $\lambda_i\ge\sigma-\frac43\ge b-\frac43>0$. For $(u,v)=(1,-1)$ the weights are $\frac23,\frac23,b-\frac43$.

For a law of a pair $(X,Y)$ in an abelian group put
\[
 J=H(X,Y),\qquad e=J-H(D),\qquad h=J-2e,\qquad r_i=H(V_i)-e
\]
and
\begin{equation}\label{excess}
 \Exc=(\sigma-1)J+(2-\sigma)H(D)-\sum_i\lambda_iH(V_i)=h-\sum_i\lambda_ir_i .
\end{equation}
All these numbers are additive for independent pairs, and $e\ge0$. The two expressions for $\Exc$ agree because $\sum\lambda_i=\sigma$.

\begin{prop}[Stone \cite{Stone}; for $D=X-Y$ Chandler \cite{ChandlerSD}]\label{stone}
We have $\SD(u,v)=\sigma$ if and only if $\Exc\le0$ for every finitely supported law on pairs in an abelian group.
\end{prop}

One direction is short. Given a finite set $E$ of real pairs, choose one pair in $E$ for each value of $D$ and take the uniform law on these pairs. Then $J=H(D)=\log|D(E)|$, and $\Exc\le0$ gives $\log|D(E)|\le\sum\lambda_iH(V_i)\le\sigma\log\max_i|V_i(E)|$. So $\SD(u,v)\le\sigma$, and the opposite inequality is Shin's theorem. For the other direction we need two lemmas, which are also the basis of Sections~\ref{twoproof} and~\ref{fieldproof}.

\subsection{Discrete Gaussian noise}

For $z=(z_1,z_2,z_3)$ close to $(1,1,1)$ there is a Gaussian pair $(X,Y)$ for which $X,Y,X+Y$ have variances $z_1,z_2,z_3$. The determinant of its covariance matrix and the variance of $D$ are
\[
 \Pi(z)=z_1z_2-\tfrac14(z_3-z_1-z_2)^2,\qquad U(z)=d_1z_1+d_2z_2+d_3z_3 .
\]

\begin{lem}\label{noise}
Let $z$ be as above, $n,k_0\ge1$, $\eta>0$, and let $S\subset\Z^n$ be finite. There are a real number $\Lambda$ and a finitely supported law on $\Z^2$ such that $n$ independent copies form a pair $\mathbf N$ of vectors in $\Z^n$ with the following properties. Each equation holds up to an error of at most $\eta$, and $V$ is any of the forms $X,Y,X+Y,D$.
\begin{enumerate}
\item $J=n(2\Lambda+\frac12\log\Pi)$, \ $H(D)=n(\Lambda+\frac12\log U)$, \ $H(V_i)=n(\Lambda+\frac12\log z_i)$.
\item $H(V(\mathbf N)\bmod k)=n\log k$ for $1\le k\le k_0$.
\item $H(V(\mathbf N)+a)=H(V(\mathbf N))$ for every random $a\in S$ independent of $\mathbf N$.
\end{enumerate}
\end{lem}
\begin{proof}
Multiply the Gaussian density by a continuous function with values in $[0,1]$ and compact support that is $1$ on a large ball, and normalize. Call the result $g$. Complete the primitive form $V$ to a unimodular pair of forms, and let $g_V$ be the marginal density of $V$. As the ball grows, $g$ and the $g_V$ converge to the Gaussian densities and are dominated by twice these. So by dominated convergence their differential entropies converge to those of the Gaussian. Fix $g$ with small error. For a large integer $M$ give $(i,j)\in\Z^2$ a mass proportional to $g(i/M,j/M)$. By uniform continuity the mass of $(i,j)$ is $M^{-2}(g(i/M,j/M)+o(1))$, uniformly. In unimodular coordinates we see that $V=a$ has mass $M^{-1}(g_V(a/M)+o(1))$, uniformly in $a$, and that each residue class modulo $k$ has mass $1/k+o(1)$. As $t\log t$ is continuous on $[0,\infty)$, the entropies are $2\log M+h(g)+o(1)$ and $\log M+h(g_V)+o(1)$, where $h$ is differential entropy. This gives (i) with $\Lambda=\log M+\frac12\log(2\pi\mathrm e)$, and (ii). For (iii) note that $V(\mathbf N)+a$ has the mass $M^{-n}(\prod_jg_V(y_j/M)+o(1))$ at $y$, uniformly, for every such $a$, because the shifts $a/M$ tend to zero.
\end{proof}

By (i) and \eqref{excess} the excess of $\mathbf N$ is $n\Exc_0(z)$, up to $O(\eta)$, where
\[
 \Exc_0(z)=\tfrac{\sigma-1}2\log\Pi(z)+\tfrac{2-\sigma}2\log U(z)-\tfrac12\sum_i\lambda_i\log z_i .
\]

\begin{lem}\label{flat}
At $z=(1,1,1)$ the noise has $h=nT$ and $r_i=nR$ up to $O(\eta)$, where
\[
 T=\log Q+c,\qquad R=\tfrac12\log Q+c,\qquad T/R=\sigma .
\]
Moreover $\Exc_0(z)=O(\max_i|\log z_i|^2)$ near this point.
\end{lem}
\begin{proof}
Here $\Pi=\frac34$, $U=Q$ and $c=\frac12\log\frac43$. So $e/n=\Lambda-c-\frac12\log Q$, and the values of $h=2H(D)-J$ and $r_i$ follow. By \eqref{sigma}, $\sigma=2-c/R=T/R$. Hence $\Exc_0(1,1,1)=T-\sigma R=0$. All partial derivatives of $\Pi$ at $(1,1,1)$ are $\frac12$. So with respect to $\frac12\log z_i$ the functions $\frac12\log\Pi$ and $\frac12\log U$ have the derivatives $\frac23$ and $d_i/Q$. Therefore the derivative of $\Exc_0$ is $\frac23(\sigma-1)+(2-\sigma)d_i/Q-\lambda_i=0$.
\end{proof}

\subsection{Slices of a type class}

\begin{lem}\label{slice}
Consider a law on pairs of integer vectors, with finite support and rational masses, and let $t>e$. Let $\mathcal K$ be a finite set of pairs $(V,k)$, where $V$ is one of $X,Y,X+Y,D$ and $k\ge2$, with
\begin{equation}\label{residue}
 H(V)-H(V\bmod k)<t .
\end{equation}
For all large multiples $N$ of some integer there is a finite set $E$ of pairs of integer vectors with these properties.
\begin{enumerate}
\item $D$ is injective on $E$ and $\log|E|\ge N(J-2t)-o(N)$.
\item $\log|V_i(E)|\le N\max(H(V_i)-t,0)+o(N)$ for $i=1,2,3$.
\item If $(V,k)\in\mathcal K$, then two elements of $V(E)$ that are congruent modulo $k$ are equal.
\end{enumerate}
\end{lem}
\begin{proof}
Let $N$ be a multiple of the common denominator of the masses, and let $\mathcal T$ be the set of sequences of length $N$ in the support in which each atom occurs with its exact frequency. We regard an element of $\mathcal T$ as a pair of long integer vectors. Then $|\mathcal T|=2^{NJ+o(N)}$. For a function $V$ of the pair, $V(\mathcal T)$ is the set of sequences with the type of the law of $V$, so $|V(\mathcal T)|=2^{NH(V)+o(N)}$. The symmetric group acts transitively on it, so all fibres of $V$ on $\mathcal T$ have the same size. The same applies to functions of $V$.

Let $q=2^{\lceil Nt\rceil}$, and let $\mathcal R$ be a random linear functional with independent uniform coefficients in $\Z/q\Z$. If two different vectors have entries bounded by a constant, their images under $\mathcal R$ agree with probability at most $K_0/q$, where $K_0$ depends only on the bound: condition on all coefficients but one at which the vectors differ. Delete an element of $\mathcal T$ if one of the following holds.
\begin{itemize}[leftmargin=1.6em,itemsep=2pt,topsep=4pt]
\item Another element of $\mathcal T$ has the same $D$ and the same $\mathcal R(X)$.
\item For some $(V,k)\in\mathcal K$ there is a different vector in $V(\mathcal T)$ that is congruent to its $V$ modulo $k$ and has the same image under $\mathcal R$.
\item For some $i$ the number of vectors in $V_i(\mathcal T)$ with the same image under $\mathcal R$ as its $V_i$ is more than $16(1+K_0|V_i(\mathcal T)|/q)$.
\end{itemize}
In the first case the other element has a different $X$, since $v\ne0$, and there are $2^{Ne+o(N)}$ candidates. In the second there are $2^{N(H(V)-H(V\bmod k))+o(N)}$ candidates. As $t$ is larger than both exponents, the expected proportion of elements deleted for these reasons is $o(1)$. The third reason has probability at most $\frac1{16}$ for each $i$, by Markov's inequality. So for large $N$ there is an $\mathcal R$ for which at least half of $\mathcal T$ remains. Let $E$ be a largest set of remaining elements with the same $\mathcal R(X)$ and the same $\mathcal R(Y)$. Its size is at least $|\mathcal T|/(2q^2)$. On $E$ also $\mathcal R(X+Y)$ and $\mathcal R(D)$ are constant. Now (iii), the injectivity in (i), and (ii) follow from the three rules.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{stone}]
Suppose that a law on pairs in an abelian group has $\Exc=\eps>0$. We will show $\SD(u,v)>\sigma$. The entries generate a finitely generated group. Reducing free coordinates modulo large integers does not identify any of the finitely many values of $X,Y,X+Y,D$ or of the pair. So we may assume that the law lives on $\prod_{j\le l}\Z/q_j\Z$. Let $H_i$ be the entropy of $V_i$ for this law. For $n\ge l$ put $q_j=1$ for $l<j\le n$, so that the law lives on $\prod_{j\le n}\Z/q_j\Z$. Let $(\hat X,\hat Y)$ be the lift with coordinates in $[0,q_j)$. Take noise $\mathbf N$ as in Lemma~\ref{noise}, independent of this law, with the parameters $z_i=2^{-2H_i/n}$, and consider the pair of integer vectors
\[
 \bigl(\hat X_j+q_jX(\mathbf N)_j,\ \hat Y_j+q_jY(\mathbf N)_j\bigr)_{j\le n}.
\]
The pair determines the original pair and $\mathbf N$, so its entropy is the sum of the two entropies. For a form $V$, reduction modulo the $q_j$ gives the original $V$. Given this residue, subtract its representative in $\prod_j[0,q_j)$ and divide by the $q_j$. The result is $V(\mathbf N)+a$ with a carry $a$ from a finite set that does not depend on the noise, and $a$ is independent of $\mathbf N$. By Lemma~\ref{noise}(iii) the entropy of $V$ is again the sum of the two entropies, up to $\eta$. In particular all three input entropies equal $n\Lambda$ up to $2\eta$. By Lemma~\ref{flat} the excess is $\eps+nO(n^{-2})+O(\eta)$, and $r_i=nR+O(1)$. Take $n$ large and then $\eta$ small. We obtain a law on integer vectors for which $r_i>0$ and, since the $r_i$ are almost equal and $\sum\lambda_i=\sigma$,
\begin{equation}\label{strict}
 h>\sigma\max_ir_i .
\end{equation}
By continuity we may change the masses on the same support to rational numbers. We apply Lemma~\ref{slice} with $\mathcal K=\varnothing$ and $t=e+\tau$, where $\tau>0$ is small. Then $\log|D(E)|\ge N(h-2\tau)-o(N)$ and $\log|V_i(E)|\le N(\max_ir_i-\tau)+o(N)$. A linear map $(w_j)\mapsto\sum_jw_jM^j$ with a large integer $M$ sends $E$ to a set of pairs of integers without identifying values of $D$. If $\tau$ is small and $N$ is large, this set shows $\SD(u,v)>\sigma$.
\end{proof}

The proof shows that \eqref{strict} for a law on integer vectors with $r_i>0$ already implies $\SD(u,v)>\sigma$.

\section{Two sections}\label{twoproof}

\begin{proof}[Proof of Theorem~\ref{two}]
Assume (i) and let $A,B,C\subseteq G_m$ be arbitrary. If the set in \eqref{twosec} is not empty, choose for each of its elements one pair $(x,y)$ and take the uniform law on these pairs. Then $J=H(D)$ is the logarithm of the left side of \eqref{twosec}, and $\Exc\le0$ gives \eqref{twosec}. This works for any abelian group, and $A,B$ need not be sections.

Now suppose that (i) fails. Then there is a finite set $E_0$ of real pairs with $|D(E_0)|>\max_i|V_i(E_0)|^b$. Remove pairs until $D$ is injective on $E_0$. The coordinates generate a free abelian group of finite rank. As at the end of the last proof, we map it to $\Z$ without identifying values of $D$ on $E_0$. So we may assume $E_0\subset\Z^2$. The uniform law on $E_0$ has $e=0$ and $\Exc>0$.

\emph{A law with room for the parities.} We add $n$ independent copies of noise as further coordinates, using Lemma~\ref{noise} with
\[
 z=(1-\delta,\,1-\delta,\,1),\qquad\delta=n^{-2/3},\qquad\eta=1/n .
\]
Here $\Pi=\frac14(3-4\delta)$ and $U=3-4\delta$. So up to $O(\eta)$ the noise contributes $n(\Lambda-1)$ to $e$. We follow five quantities; $O(1)$ refers to the contributions of $E_0$ and $\eta$.
\begin{align*}
 e-H(V)+H(V\bmod2)&=-\tfrac n2\log(1-\delta)+O(1)\qquad(V=X,Y),\\
 e-H(D)+H(D\bmod4)&=n\bigl(1-\tfrac12\log(3-4\delta)\bigr)+O(1),\\
 H(X)-e,\ H(Y)-e&=n\bigl(1+\tfrac12\log(1-\delta)\bigr)+O(1),\\
 H(X+Y)-e&=n+O(1).
\end{align*}
All of these tend to infinity; for the first line this holds because $n\delta=n^{1/3}$. By Lemma~\ref{flat} the noise changes $\Exc$ only by $O(n\delta^2)+O(\eta)=O(n^{-1/3})$. We fix a large $n$. Then for the resulting law $\Exc>0$, and the quantities above are positive. After a small change of the masses these are rational, and there is $t>e$ with
\begin{equation}\label{margins}
\begin{gathered}
 H(X)-H(X\bmod2)<t,\qquad H(Y)-H(Y\bmod2)<t,\qquad H(D)-H(D\bmod4)<t,\\
 H(V_i)>t\ \ (i=1,2,3),\qquad \Exc>c\,(t-e).
\end{gathered}
\end{equation}

\emph{The slice.} Apply Lemma~\ref{slice} with $\mathcal K=\{(X,2),(Y,2),(D,4)\}$. Let $A,B,C$ be the images of $X(E),Y(E),(X+Y)(E)$ modulo $2^r$, where $r\ge2$. By (iii) for $(X,2)$ and $(Y,2)$, the sets $A$ and $B$ are sections. By (i), and (iii) for $(D,4)$, the values of $D$ on $E$ are different modulo $4$, and so also modulo $2^r$. So the left side of \eqref{twosec} is at least $|E|$. By (i) and (ii) the logarithm of the left side minus that of the right side is at least
\[
 N\Bigl(J-2t-\tfrac23\bigl(H(X)+H(Y)-2t\bigr)-w\bigl(H(X+Y)-t\bigr)\Bigr)-o(N)=N\bigl(\Exc-c(t-e)\bigr)-o(N).
\]
Here we used $\Exc=J-ce-\frac23(H(X)+H(Y))-wH(X+Y)$ and $2-\frac43-w=c$. By \eqref{margins} this is positive for large $N$. So (ii) fails, for $\Z/4\Z$ and for $\Z/2^r\Z$.
\end{proof}

\begin{rem}
The proof cannot give a third section. That would need $H(X+Y)-H(X+Y\bmod2)<t$. But for integer laws $X+Y$ and $D=X-Y$ determine the pair and have the same parity, so
\[
 H(X+Y\mid X+Y\bmod2)-e=I(X+Y;\,D\mid X+Y\bmod2)\ge0,
\]
and the cost $c(t-e)$ cannot be made small by a perturbation of this kind. This does not show that the two problems are different.
\end{rem}

\section{One finite field}\label{fieldproof}

\begin{lem}\label{fill}
Let $E$ be a finite set of pairs in $\F_p^N$ on which $D$ is injective, and let $m\ge1$ with $|E|\ge p^m$. Then $M_p(m)\le3\lceil m\log p\rceil\max_i|V_i(E)|$.
\end{lem}
\begin{proof}
Apply a uniform random linear map $\F_p^N\to\F_p^m$ to all vectors. Two different values of $D$ have the same image with probability $p^{-m}$. Let $\nu_s$ be the number of elements of $E$ whose $D$ is mapped to $s$. Then
\[
 \Ex\sum_s\nu_s^2=|E|+|E|(|E|-1)p^{-m}<2|E|^2p^{-m},
\]
because $|E|\ge p^m$. By the Cauchy--Schwarz inequality, for some linear map more than $p^m/2$ values $s$ are attained. For random translates of this set of values the expected number of points missed by $k$ of them is less than $p^m2^{-k}$. So $k=\lceil m\log p\rceil$ suitable translates cover $\F_p^m$. Since $p$ does not divide both $u$ and $v$, a translation of the values of $D$ results from translating $X$ and $Y$ by suitable constants, and $X+Y$ by their sum. Let $B$ be the union of the translated images of $X(E)$, $Y(E)$ and $(X+Y)(E)$ over all $k$ translates.
\end{proof}

\begin{lem}\label{residuelaw}
Consider a law on pairs of integer vectors with $r_i>0$ for all $i$ and $H(D\bmod p)>h>0$. Then
\[
 \limsup_{m\to\infty}\frac{\log M_p(m)}{m\log p}\le\frac{\max_ir_i}h .
\]
\end{lem}
\begin{proof}
By continuity we may assume rational masses. We have $H(D)-H(D\bmod p)<H(D)-h=e$. So for $t=e+\tau$ with small $\tau>0$ we can apply Lemma~\ref{slice} with $\mathcal K=\{(D,p)\}$. By (i) and (iii) $D$ is injective on $E$ modulo $p$. So the reduction of $E$ modulo $p$ has $|E|$ elements, $\log|E|\ge N(h-2\tau)-o(N)$, and at most $2^{N(\max_ir_i-\tau)+o(N)}$ values of each $V_i$. For given $m$ let $N$ be the least admissible number for which this lower bound for $|E|$ is at least $p^m$. Then $N\sim m\log p/(h-2\tau)$ as $m\to\infty$. Lemma~\ref{fill} gives the upper limit $(\max_ir_i-\tau)/(h-2\tau)$. Let $\tau\to0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{field}]
Cartesian products show $M_p(m+n)\le M_p(m)M_p(n)$. So the limit $\ell$ exists and is the infimum of $\log M_p(m)/(m\log p)$. The condition on $p$ says
\[
 \log p>\log Q+c=T .
\]
For noise with $z=(1,1,1)$ and one copy, $h$ is close to $T$, each $r_i$ is close to $R$, and $H(D\bmod p)$ is close to $\log p$. So Lemma~\ref{residuelaw} gives $\ell\le R/T=1/\sigma$.

(i)$\Rightarrow$(ii). Let $B$ be as in the definition of $M_p(m)$. Choose one pair with $x,y,x+y\in B$ for each value of $D$ and take the uniform law. By Proposition~\ref{stone}, $m\log p=J=H(D)\le\sum\lambda_iH(V_i)\le\sigma\log|B|$.

(ii)$\Rightarrow$(iii) is clear, since $\ell\le1/\sigma$.

(iii)$\Rightarrow$(i). Suppose that (i) fails. As in Section~\ref{twoproof} there is a finite set $E_0\subset\Z^2$ on which $D$ is injective, with $|E_0|>\max_i|V_i(E_0)|^\sigma$. Its uniform law has $e=0$ and $h>\sigma\max_ir_i$. Add $n$ copies of noise with $z=(1,1,1)$. They contribute $nT$ to $h$, $nR$ to each $r_i$ and $n\log p$ to $H(D\bmod p)$, up to $O(\eta)$. Since $T=\sigma R$, for small $\eta$ we still have $h>\sigma\max_ir_i$. Since $\log p>T$, for large $n$ we have $H(D\bmod p)>h$. (Choose $n$ first, then $\eta$.) Also $r_i>0$. Lemma~\ref{residuelaw} gives $\ell<1/\sigma$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{lines}]
Let $u=1$, $v=-1$ and $p=5>2\sqrt3$. For a set $K$ write $2K=\{2x:x\in K\}$. We compare $M_5(m)$, $A_m$ and $L_m$.

If $x,y,x+y\in B$ and $d=x-y$, then $2y,x+y,2x$ is a progression with step $d$ in $B\cup2B$. So $A_m\le2M_5(m)$. Conversely, a progression $z-d,z,z+d$ in $K$ gives $x=z+d$, $y=z-d$ in $K$ with $x+y=2z\in2K$ and $x-y=2d$, and $2d$ runs through $\F_5^m$. So $M_5(m)\le2A_m$.

Clearly $L_m\le A_m$. Any three points of a line over $\F_5$ form a progression in some order: an affine parameter takes the other two points to $3,4$, and then the three points are $0,1,2$. If $K$ has three points on a line with direction $d\neq0$, it therefore contains a progression with step $\pm d$ or $\pm2d$, and $K\cup2K$ contains progressions with both kinds of steps, since $4=-1$. The step $0$ needs one point. So $A_m\le2L_m$.

Hence $\log M_5(m)$, $\log A_m$ and $\log L_m$ differ by $O(1)$. If one of the two bounds in the corollary holds for all $m$, then $\ell\ge1/b$, and $\SD(1,-1)=b$ by Theorem~\ref{field}. Conversely, assume $\SD(1,-1)=b$. Let $K$ contain progressions $z_s-s,z_s,z_s+s$ for all $s$ in a set $\Sigma$ of steps. The pairs $(z_s+s,z_s-s)$ have different $D=2s$, their coordinates lie in $K$ and their sums in $2K$. So $\log|\Sigma|\le b\log|K|$ by Proposition~\ref{stone}. For $A_m$ we have $|\Sigma|=5^m$. If $K$ has three points on a line in each of the $(5^m-1)/4$ directions, then each direction gives two steps $\pm s$, and with $s=0$ we have $|\Sigma|\ge(5^m+1)/2$. The implication to $\rho=\sqrt3/2$ follows from Theorem~\ref{two} and Proposition~\ref{three}.
\end{proof}

\section{Bounds over a fixed field}\label{bounds}

\subsection{Progressions in at most 20\,000 points}

We prove Theorem~\ref{partial}(i). The method is to count pairs with equal sums.

Let $K$ be a finite subset of an abelian group, $t=|K|$, and let $E\subseteq K^2$ be a set of $s$ pairs whose differences $x-y$ are all different and which have at most $h$ different sums. Write $r_K(p)$ for the number of pairs in $K^2$ with difference $p$, and $\mathbf 1_E(p)$ for the indicator of the set of differences of $E$. For two pairs $(x,y),(x',y')\in E$ with $x+y=x'+y'$ put
\[
 p=x-x'=y'-y,\qquad q=x-y'=x'-y .
\]
Then $x-y=p+q$ and $x'-y'=q-p$, so $p,q$ determine both pairs. Let $T_{pq}\in\{0,1\}$ be the number of such pairs of pairs. By the Cauchy--Schwarz inequality the total mass of $T$ is at least $s^2/h$. We use the following fact. If a matrix with entries in $[0,1]$ has total mass $\mu$, row sums $a_i$ and column sums $b_j$, then
\begin{equation}\label{matrix}
 \mu^{1+\gamma}\le\Bigl(\sum_ia_i^\gamma\Bigr)\Bigl(\sum_jb_j^\gamma\Bigr)\qquad(0<\gamma<1).
\end{equation}
To see this for $\mu>0$, divide the matrix by $\mu$. The entropy of the resulting law is at least $\log\mu$ and at most the sum of the entropies of the two marginals. By Jensen's inequality a probability vector $\omega$ has entropy at most $(1-\gamma)^{-1}\log\sum\omega_i^\gamma$.

\begin{lem}\label{local}
In this situation $s^2/h\le2t^2+(t^2-s)^{4/3}$.
\end{lem}
\begin{proof}
In row $p=0$ of $T$ the two pairs are equal, and in column $q=0$ each is the reversal of the other. Delete both, which costs at most $2s$. In the remaining matrix the sum of row $p$ is at most $r_K(p)(r_K(p)-1)$, because $(x,x')$ and $(y',y)$ are different pairs with difference $p$. In the same way the sum of column $q$ is at most $r_K(q)(r_K(q)-1)$. Multiply each row $p$ with $r_K(p)>0$ by $(r_K(p)-\mathbf 1_E(p))/r_K(p)$. This costs at most $\sum_p\mathbf 1_E(p)(r_K(p)-1)\le t^2-s$. Then do the same with the columns. Now the sums of row $p$ and column $p$ are at most $(r_K(p)-\mathbf 1_E(p))^2$, and the remaining mass is at least $s^2/h-2t^2$. The square roots of the row sums add up to at most $\sum_p(r_K(p)-\mathbf 1_E(p))=t^2-s$, and so do those of the column sums. If the mass is positive, apply \eqref{matrix} with $\gamma=\frac12$.
\end{proof}

Let $G_h(t)$ be the largest integer $s$ with $0\le s\le t^2$ that satisfies the inequality of the lemma. Since $s^2/h$ increases in $s$ and the right side decreases, the inequality holds exactly for $s\le G_h(t)$. Moreover $G_h(t)$ is nondecreasing in $h$.

The rows and columns of $T$ are again of the type considered. For fixed $p$ the pairs $(x',y)$ lie in $(K\cap(K-p))^2$. They have different differences $q$, and their sums $x+y-p$ take at most $h$ values. For fixed $q$ the pairs $(x,x')$ lie in $(K\cap(K+q))^2$. They have different differences $p$, and their sums $x+y+q$ take at most $h$ values. Hence the sum of row $p$ of $T$ is at most $G_h(r_K(p))$ and the sum of column $q$ is at most $G_h(r_K(q))$.

\begin{proof}[Proof of Theorem~\ref{partial}(i)]
Let $K\subseteq\F_5^m$ with $|K|=h$, let $\Sigma$ be the set of steps of progressions $z-d,z,z+d$ in $K$, and $M=|\Sigma|$. For $h\le2$ only $d=0$ occurs. Let $3\le h\le20\,000$. For $d\in\Sigma$ choose one progression and the pair $(z+d,z-d)$. These $M$ pairs form a set $E\subseteq K^2$ with different differences $2d$ and with sums in $2K$, so we can use the matrix $T$ with $s=M$. Put
\[
 \lambda(p)=2\cdot\mathbf 1_\Sigma(p)+\mathbf 1_\Sigma(2p),\qquad\sum_p\lambda(p)=3M .
\]
We claim $r_K(p)\ge\lambda(p)$. For $p=0$ this is $h\ge3$. Let $p\ne0$. A progression $z-p,z,z+p$ gives two pairs of difference $p$, and a progression $z-2p,z,z+2p$ gives the pair $(z-2p,z+2p)$, since $-4=1$. If both steps occur and this pair is one of the first two, then the two progressions lie on the same line. They are not equal as sets, since the sum of the three points is three times the middle point, and the middle point determines the step up to sign. So $K$ has at least four points on this line, and these give at least three pairs with difference $p$.

A computation with integers, described below, shows for $0\le r\le20\,000$ and $0\le\lambda\le\min(r,3)$ that
\begin{equation}\label{localineq}
 \bigl[G_{20\,000}(r)-\tfrac{13}3\lambda\bigr]_+^{4/7}\le\tfrac{437}{200}(r-\lambda),
\end{equation}
where $[\cdot]_+$ is the positive part. Scale down each row $p$ of $T$ so that its sum decreases by $\frac{13}3\lambda(p)$, or to zero if it is smaller. Do the same with the columns, using the factors calculated from the original column sums. This costs at most $2\cdot\frac{13}3\cdot3M=26M$. Afterwards the sum of row $p$ is at most $[G_{20\,000}(r_K(p))-\frac{13}3\lambda(p)]_+$, and likewise for the columns. By \eqref{localineq} and \eqref{matrix} with $\gamma=\frac47$,
\begin{equation}\label{global}
 3M\le h^2,\qquad\Bigl[\frac{M^2}h-26M\Bigr]_+^{11/7}\le\Bigl(\frac{437}{200}\Bigr)^2(h^2-3M)^2 .
\end{equation}
Let $m_0$ be the least integer with $m_0>h^{95/53}$. The computation shows for each $h$ from $3$ to $20\,000$ that \eqref{global} fails for $M=m_0$. It then fails for all $M\ge m_0$, because the left side of the second inequality increases for $M\ge 26h$ and the right side decreases while $3M\le h^2$. So $M\le h^{95/53}$.

Finally $95/53<b$ since $4^{95}<12^{53}$, and $20\,000^{95/53}>5^{11}$. Let $m\le11$. If $K$ has a progression with every step, then $5^m\le|K|^{95/53}$ if $|K|\le20\,000$, and $5^m\le 5^{11}<|K|^{95/53}$ otherwise. So $|K|\ge5^{m/b}$. If $K$ has three points on a line in each direction, then $M\ge(5^m+1)/2$, as in the proof of Corollary~\ref{lines}, and we argue in the same way.
\end{proof}

The program \texttt{check/steps.py} finds $G_{20\,000}(r)$ by bisection. It checks \eqref{localineq} in $79\,998$ cases after raising it to the seventh power. For $197$ of the $19\,998$ values of $h$ it finds $3m_0>h^2$. For the others it checks $m_0>26h$ and the reverse of \eqref{global} after raising it to the seventh power.

\subsection{Sets close to the conjectured size}

\begin{proof}[Proof of Theorem~\ref{partial}(ii)]
Let
\[
  a=2^R=\frac{2\sqrt Q}{\sqrt3},\qquad 2^T= a\sqrt Q=\frac{\sqrt3}2 a^2=\frac{2Q}{\sqrt3}<p .
\]
We construct for each $n\ge2$ a set of $\gg2^{Tn}/\sqrt n$ pairs in $\F_p^n$ with different values of $D$ and with $O(a^n)$ values of each $V_i$. Implied constants depend on $u,v,p$ only. Let $\omega_n$ be the volume of the unit ball in $\R^n$. For $s>0$ let $\mathcal S$ be the set of integer pairs $x,y\in\Z^n$ with
\[
 (1-1/n)s^2\le\|z\|^2\le s^2\qquad\text{for }z=x,\ y,\ x+y .
\]

\emph{The size of $\mathcal S$.} For fixed $n$ and large $s$ we claim
\begin{equation}\label{shell}
 |\mathcal S|\gg\frac1{\sqrt n}\Bigl(\frac{\sqrt3}2\Bigr)^n(\omega_ns^n)^2 .
\end{equation}
It suffices to bound the volume of the corresponding region for $s=1$. Let $z=x+y$ lie in the shell $1-1/n\le\|z\|^2\le1$, put $z_0=z/\|z\|$, and write $x=z/2+\tau z_0+y_0$ with $y_0\perp z$, so $y=z/2-\tau z_0-y_0$. Restrict to
\[
 |\tau|\le\frac1{8n},\qquad\frac34-\frac1{2n}\le\|y_0\|^2\le\frac34-\frac1{4n}.
\]
The squared norms of $x$ and $y$ are $\|z\|^2/4\pm\tau\|z\|+\tau^2+\|y_0\|^2$. They lie between $1-\frac7{8n}$ and $1-\frac1{8n}+\frac1{64n^2}$, so in the required interval. The shell for $z$ has volume at least $(1-\mathrm e^{-1/2})\omega_n$. The region for $y_0$ has volume
\[
 \omega_{n-1}\Bigl(\frac{\sqrt3}2\Bigr)^{n-1}\Bigl[\Bigl(1-\frac1{3n}\Bigr)^{(n-1)/2}-\Bigl(1-\frac2{3n}\Bigr)^{(n-1)/2}\Bigr],
\]
and the bracket is bounded below by a positive constant. The interval for $\tau$ has length $1/(4n)$, and $\omega_{n-1}\gg\sqrt n\,\omega_n$. The map $(x,y)\mapsto(x,z)$ preserves volume. This gives \eqref{shell}.

\emph{Fibres.} Besides $D=ux+vy$ consider
\[
 D'=\frac{(v-u/2)\,x-(u-v/2)\,y}Q .
\]
On $\mathcal S$ we have $\langle x,y\rangle=s^2(-\frac12+O(1/n))$, so $\|\alpha x+\beta y\|^2=s^2(\alpha^2-\alpha\beta+\beta^2+O(1/n))$ for fixed $\alpha,\beta$. This gives
\[
 \|D\|\le s\sqrt Q\,(1+O(1/n)),\qquad\|D'\|\le\frac sa(1+O(1/n)),
\]
because $(v-\frac u2)^2+(v-\frac u2)(u-\frac v2)+(u-\frac v2)^2=\frac34Q$. Two integer pairs with the same $D$ differ by $(vj,-uj)$ with $j\in\Z^n$, since $u,v$ are coprime, and then their values of $D'$ differ by exactly $j$. A ball of radius $t$ contains at most $\omega_n(t+\sqrt n/2)^n$ points of any translate of $\Z^n$.

Let $\lambda>0$ be a small constant and $q$ a large prime, and choose $s$ with $\omega_ns^n=\lambda q\,a^n$. For fixed $n$ let $q$ be sufficiently large. Then, with a constant $C_1$ independent of $n$ and $\lambda$,
\begin{itemize}[leftmargin=1.6em,itemsep=2pt,topsep=4pt]
\item at most $C_1\lambda q$ pairs in $\mathcal S$ have a given value of $D$, by the bound for $D'$;
\item at most $C_1\lambda q\,(2^T/p)^n\le C_1\lambda q$ values of $D$ on $\mathcal S$ lie in a given residue class modulo $p$, by the bound for $D$;
\item each of $x,y,x+y$ takes at most $C_1\lambda q\,a^n$ values on $\mathcal S$.
\end{itemize}
Moreover $s=O_n(q^{1/n})$ and $n\ge2$, so that reduction modulo $q$ is injective on the values of $x,y,x+y,D$.

\emph{One linear form.} Let $\mathcal R:\Z^n\to\Z/q\Z$ be a uniform random linear form. Delete a pair from $\mathcal S$ if another pair has the same $D$ and the same $\mathcal R(x)$, or if a different value of $D$ in the same class modulo $p$ has the same image under $\mathcal R$. For each competitor the probability is $1/q$. (If two pairs have the same $D$, then their $x$ are different.) So a pair is deleted with probability at most $2C_1\lambda<\frac14$. For $z=x,y,x+y$ the expected number of values with the same image as the given one is at most $1+C_1\lambda a^n$. Delete the pair also if one of these numbers is more than $16$ times this bound. This has probability at most $\frac3{16}$. So for some $\mathcal R$ at least half of $\mathcal S$ remains. Fix the most frequent values of $\mathcal R(x),\mathcal R(y)$ among the remaining pairs. We obtain a set of at least $|\mathcal S|/(2q^2)\gg n^{-1/2}(\frac{\sqrt3}2 a^2)^n=n^{-1/2}2^{Tn}$ pairs on which the values of $D$ are different modulo $p$, with $O(a^n)$ values of $x$, of $y$ and of $x+y$.

\emph{Conclusion.} Given $m$, choose $n=(m\log p+\frac12\log m)/T+O(1)$ such that this set has at least $p^m$ elements. Lemma~\ref{fill} gives $M_p(m)=O(ma^n)$. Since $a^n=2^{Rn}$ and $R/T=1/\sigma$, this is $O(m\cdot m^{1/(2\sigma)}p^{m/\sigma})$. For $A_m$ use $A_m\le2M_5(m)$.
\end{proof}

\section{Groups of order at most five}\label{smallsec}

In this section $G$ is a finite abelian group of order $n$, and we write $S=X+Y$, $D=X-Y$ and $J=H(X,Y)$. We prove Theorem~\ref{small}. The inequality \eqref{small-ineq} is handled through a dual inequality for functions. A maximizer in this dual inequality can be excluded near uniform functions and near subgroups by hand, and elsewhere by a finite computation.

\subsection{The dual inequality}

Put
\[
 s=\tfrac{19}{24},\qquad p=\tfrac{19}{16},\qquad q=\tfrac{19}{11},\qquad q'=\tfrac{19}8,\qquad r=\tfrac{19}{13},
\]
so that $\frac1q+\frac1{q'}=1$ and $\frac1q+\frac1r=\frac1s$. For nonnegative functions $f,g,k$ on $G$ let
\[
 m_d=\sum_{x-y=d}f(x)g(y)k(x+y),\qquad\Phi=\sum_dm_d^s .
\]
Norms are with respect to counting measure.

\begin{lem}\label{dual}
Inequality \eqref{small-ineq} holds for all laws on $G$ if and only if
\begin{equation}\label{norm}
 \Phi\le(\|f\|_p\|g\|_p\|k\|_q)^s\qquad\text{for all }f,g,k\ge0 .
\end{equation}
If \eqref{norm} fails, let $f,g,k$ maximize $\Phi$ among triples with all three norms equal to one. Then $\mu(x,y)=\Phi^{-1}m_{x-y}^{s-1}f(x)g(y)k(x+y)$, with $\mu=0$ where $m_{x-y}=0$, is a law that violates \eqref{small-ineq}, and its marginals on $X,Y,S$ are $f^p,g^p,k^q$.
\end{lem}
\begin{proof}
Given a law, let $f^p,g^p,k^q$ be the laws of $X,Y,S$. Gibbs' inequality, applied for each value of $D$ and then to $D$, gives
\begin{equation}\label{gibbs}
 \log\Phi\ge H(D)+s\bigl(J-H(D)\bigr)-\tfrac{16}{24}\bigl(H(X)+H(Y)\bigr)-\tfrac{11}{24}H(S).
\end{equation}
So \eqref{norm} implies \eqref{small-ineq}. Conversely let \eqref{norm} fail and let $f,g,k$ be a maximizer, which exists by compactness. Then $\mu$ has total mass one. If $f(x)>0$, multiply $f(x)$ by $\mathrm e^\eps$. The derivative of $\log\Phi-s\log\|f\|_p$ at $\eps=0$ is $s\,\mu(X=x)-sf(x)^p$, and it vanishes. If $f(x)=0$, then $\mu(X=x)=0$. So $f^p$ is the law of $X$, and similarly for $g$ and $k$. For the law $\mu$ there is equality in \eqref{gibbs}, and $\Phi>1$. So $\mu$ violates \eqref{small-ineq}.
\end{proof}

Let $f,g,k$ be such a maximizer and $\mu$ its law. Let $E_X,E_Y,E_S$ be events that depend only on $X,Y,S$, and put $w_X=w_Y=\frac23$, $w_S=\frac{11}{24}$. For two different variables $i,j$ we have
\begin{equation}\label{restrict}
 \mu(E_i\cap E_j)\le\mu(E_i)^{w_i}\mu(E_j)^{w_j}.
\end{equation}
Indeed, restrict the two functions to the events, and let $m_d'\le m_d$ be the new sums. Then $\Phi\,\mu(E_i\cap E_j)=\sum_dm_d^{s-1}m'_d\le\sum_d(m'_d)^s$, and by maximality this is at most $\Phi\,\mu(E_i)^{w_i}\mu(E_j)^{w_j}$, since $s/p=\frac23$ and $s/q=\frac{11}{24}$.

The inequality \eqref{norm} is not affected by scaling, by translating $f$ and $g$ separately (with the corresponding translation of $k$), by exchanging $f$ and $g$ (with $D$ replaced by $-D$), or by an automorphism of $G$. So from now on we normalize the maximizer by $f(0)=g(0)=1=\max f=\max g$ instead of the norms. Scaling does not change the law $\mu$, and its marginals are proportional to $f^p,g^p,k^q$.

\subsection{Subgroups of exponent two and nearly uniform functions}

\emph{Exponent two.} We have $3\Delta=I(X;Y)+I(X;S)+I(Y;S)$. If $2G=0$, then $D=S$, and
\[
 H(S)+H(D)-J=I(X;S)+I(Y;S)-I(X;Y)\le3\Delta .
\]
Since also $\Delta\ge0$, we get $\Delta\ge\frac5{24}(H(S)+H(D)-J)$, which is \eqref{small-ineq}. For \eqref{shinineq} this case is due to Chandler \cite{ChandlerSD}.

\emph{Near a subgroup.} Let $n\le5$, let $K\le G$ be a subgroup with $2K=0$, and suppose $f,g\le1/256$ outside $K$. Let $E_X,E_Y,E_S$ be the events that $X,Y,S\notin K$, and $\eps=\max(\mu(E_X),\mu(E_Y))$. The marginals give $\eps\le4\cdot256^{-p}=2^{-15/2}<2^{-7}$. If one of the events occurs, then at least two occur. Hence $\mu(E_S)\le2\eps$, and \eqref{restrict}, applied to the variable among $X,Y$ with the larger probability, gives
\[
 \eps\le\eps^{4/3}+\eps^{2/3}(2\eps)^{11/24} .
\]
If $\eps>0$, then $1\le\eps^{1/3}+2^{11/24}\eps^{1/8}<2^{-7/3}+2^{-5/12}<\frac15+\frac34$, a contradiction. So $\eps=0$, and $\mu$ is a law on $K$ that violates \eqref{small-ineq}. This contradicts the first case.

\emph{Nearly uniform functions.} Suppose $\frac12\le f,g\le1$ on $G$. By concavity $\Phi^{1/s}\le n^{5/19}\sum_dm_d\le n^{5/19}\|f*g\|_{q'}\|k\|_q$. So it suffices to show $n^{5/19}\|f*g\|_{q'}\le\|f\|_p\|g\|_p$. Let $\Ex$ be the average over $G$, $f_1=f/\Ex f$, $g_1=g/\Ex g$, and let $\alpha,\beta$ be the variances of $f_1,g_1$. Since $\frac5{19}+1+\frac1{q'}=\frac2p$, we have to show
\begin{equation}\label{averages}
 \Ex(f_1\circ g_1)^{q'}\le(\Ex f_1^p)^{q'/p}(\Ex g_1^p)^{q'/p},\qquad(f_1\circ g_1)(z)=\Ex_xf_1(x)g_1(z-x).
\end{equation}
From $(f-\frac12)(f-1)\le0$ we get $1+\alpha\le\frac32\tau-\frac12\tau^2$ with $\tau=1/\Ex f$, so $\alpha\le\frac18$, and also $\beta\le\frac18$. By the Cauchy--Schwarz inequality $|f_1\circ g_1-1|\le\sqrt{\alpha\beta}\le\frac18$. As $f_1\circ g_1$ has average one and $0<q'-2<1$, Taylor's formula gives
\[
 \Ex(f_1\circ g_1)^{q'}\le1+\tfrac{q'(q'-1)}2\cdot\tfrac98\,\alpha\beta\le1+\tfrac{99}{2048}\,q'(\alpha+\beta),
\]
using $16\alpha\beta\le\alpha+\beta$. Since $f_1\le2$, Taylor's formula also gives $\Ex f_1^p\ge1+\frac{p(p-1)}22^{p-2}\alpha$. With $q'/p=2$ and $2^{-13/16}>\frac9{16}$ we get $(\Ex f_1^p)^{q'/p}\ge1+\frac{27}{512}q'\alpha$, and the same for $g_1$ and $\beta$. As $\frac{27}{512}>\frac{99}{2048}$, this proves \eqref{averages}. So here \eqref{norm} holds for all $k$.

\subsection{The computation}

By the first case it remains to prove \eqref{small-ineq} for the cyclic groups of orders $3,4,5$. The sum and the difference of a pair lie in the same coset of $2G$. For each coset $C$ choose positive numbers $\pi(d)$, $d\in C$, with sum one, and numbers $\kappa(d)\ge\pi(d)^{-5/19}$. Put
\[
 a_C(z)=\sum_{x+y=z}f(x)g(y)\kappa(x-y)\quad(z\in C),\qquad
 L(f,g)=\Bigl(\sum_C\|a_C\|_{q'}^{\,r}\Bigr)^{1/r}.
\]
By concavity, $(\sum_{d\in C}m_d^s)^{1/s}\le\sum_{d\in C}\kappa(d)m_d=\sum_{z\in C}a_C(z)k(z)\le\|a_C\|_{q'}\|k|_C\|_q$. Hölder's inequality for the sum over the cosets, with $\frac1s=\frac1r+\frac1q$, gives $\Phi^{1/s}\le L(f,g)\|k\|_q$. So \eqref{norm} holds for $f,g$ and all $k$ if
\begin{equation}\label{Lbound}
 L(f,g)\le\|f\|_p\|g\|_p
\end{equation}
for some choice of the $\pi$.

Consider a box in the $2n-2$ variables $f(x),g(x)$, $x\ne0$, where $f(0)=g(0)=1$. Fix $\kappa$ and two positive vectors $a,b$ on $G$, and put $\ell_a(f)=\langle f,a\rangle/\|a\|_{19/3}$. As $\frac{19}3$ is the exponent dual to $p$, we have $\ell_a(f)\le\|f\|_p$ and $\ell_b(g)\le\|g\|_p$. The function $L(f,g)-\ell_a(f)\ell_b(g)$ is convex in $f$ and convex in $g$. If it is negative at all corners of the box, it is therefore negative on the whole box, and \eqref{Lbound} holds there.

The programs start with the cube $[0,1]^{2n-2}$ in the variables $\sqrt{f(x)},\sqrt{g(x)}$ and bisect a longest side until each box is settled by one of these tests.
\begin{itemize}[leftmargin=1.6em,itemsep=2pt,topsep=4pt]
\item \emph{Symmetry.} By exchanging $f,g$ and multiplying the arguments by a unit we may assume that $f(1)$ is the largest of the values $f(x),g(x)$ at units $x$. Discard a box in which this is impossible.
\item \emph{Subgroup.} $f,g\le1/256$ outside $K$, with $K=2G$ for $n=4$ and $K=0$ for $n=3,5$.
\item \emph{Uniform.} $f,g\ge\frac12$.
\item \emph{Corners.} $L(f,g)<\ell_a(f)\ell_b(g)$ at all $2^{2n-2}$ corners. Here $\kappa$, $a$, $b$ are chosen for each box.
\end{itemize}
All arithmetic is with integers. Function values, $\kappa$ and $a,b$ are multiples of $2^{-32}$. The numbers $\pi$ are positive rationals with sum one, $\kappa$ is rounded up, the $q'$-th and $r$-th powers in $L$ are rounded up, and the lower bounds for $\ell_a(f)$, $\ell_b(g)$ are rounded down. Each integer root is verified by comparing powers. The subdivision ends in all three cases:
\begin{center}\small
\begin{tabular}{rrrrrrr}
\toprule
$n$ & boxes visited & settled by corners & symmetry & subgroup & uniform & depth\\
\midrule
$3$ & $263$ & $105$ & $25$ & $1$ & $1$ & $16$\\
$4$ & $1\,929$ & $853$ & $105$ & $6$ & $1$ & $24$\\
$5$ & $44\,167$ & $19\,214$ & $2\,868$ & $1$ & $1$ & $32$\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{small}]
If \eqref{small-ineq} failed on one of these groups, there would be a maximizer as in Lemma~\ref{dual}. After normalization it lies in one of the boxes, where it is excluded. This proves \eqref{small-ineq}, that is, $\Delta\ge\frac5{24}Z$ with $Z=H(S)+H(D)-J$. We have $0<c<\frac5{24}$ since $3^{12}>2^{19}$. As $\Delta\ge0$, this implies $\Delta\ge cZ$, which is \eqref{shinineq}.

If $\Delta=cZ$, then $Z\ge0$ and $\Delta\ge\frac5{24}Z$ force $Z=\Delta=0$. So $X,Y,S$ are pairwise independent. For $x$ in the support of $X$ the law of $S$ given $X=x$ is the translate of the law of $Y$ by $x$, and it does not depend on $x$. So the law of $Y$ is invariant under the group $G_X$ generated by the differences of elements of the support of $X$. Similarly the law of $X$ is invariant under $G_Y$. Hence $G_X\subseteq G_Y\subseteq G_X$, and $X,Y$ are uniform on cosets of this group. Conversely, for such laws $\Delta=Z=0$.

For the last statement let $\Pr(X=x,Y=y)$, for $0\le x\le3$ and $0\le y\le4$, be the entries of
\[
 \frac1{370}\begin{pmatrix}0&0&5&11&1\\0&11&106&50&1\\1&50&106&11&0\\1&11&5&0&0\end{pmatrix}.
\]
Here $0\le S\le7$ and $-4\le D\le3$, so the entropies are the same on $\Z$ and on $\Z/8\Z$. For a variable $V$ that takes its values with the frequencies $n_i/370$ put $K_V=\prod n_i^{n_i}$, so that $370H(V)=370\log370-\log K_V$. The integer inequalities
\begin{align*}
 (K_XK_Y)^{16}K_S^{11}&>(370^{370}K_J)^{19}K_D^5,\\
 (K_XK_Y)^{260}K_S^{179}&<(370^{370}K_J)^{309}K_D^{81}
\end{align*}
say that $\Delta<\frac5{24}Z$ and $\Delta>\frac{27}{130}Z$ for this law. As $\Delta\ge0$, we have $Z>0$. Since $c<\frac{27}{130}$, because $3^{65}>2^{103}$, we get $\Delta>cZ$.
\end{proof}

The proof does not extend to powers of these groups. A result for all powers of one group $\Z/p\Z$ with a fixed prime $p\ge5$, or of $\Z/4\Z$, would settle the conjecture for $D=X-Y$.

\section{What has been checked}\label{checks}

\emph{Lean.} The following statements have been proved in Lean~4.33.1 with Mathlib. The files are in the folder \texttt{lean} of the repository.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Lemma~\ref{pack} & \texttt{GHZ.compress}\\
Theorem~\ref{rate}, both directions, $0\le\theta\le2$ & \texttt{GHZ.entropy\_equivalence}\\
Corollary~\ref{finite} for $\theta=\frac1d\log N$ with integers $d,N\ge1$ & \texttt{GHZ.equivalence}\\
Proposition~\ref{three} for $\theta=b$ & \texttt{GHZ.section\_test}\\
Statement (ii) of Theorem~\ref{two} implies \eqref{A} & \texttt{GHZ.game\_of\_two}\\
The bounds for $M_5$, $A_m$, $L_m$ are equivalent & \texttt{GHZ.Five.all\_step}, \texttt{step\_line}\\
The law with $14$ atoms, on $\Z/8\Z$ and on $\Z$ & \texttt{GHZ.Table.cyclic\_eight}, \texttt{integers}\\
\bottomrule
\end{tabular}
\end{center}
In the sixth line the bound for lines is $2L_m\ge5^{m/b}$, which is weaker than the one in Corollary~\ref{lines} but has the same consequence. These declarations depend only on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The last part of Theorem~\ref{rate}, about $\rho$, is not formalized. Neither are the relations with $\SD$: Proposition~\ref{stone} and Theorems~\ref{two} and~\ref{field}. Theorems~\ref{partial} and~\ref{small} are also outside Lean, except for the law with $14$ atoms.

\emph{Programs.} Theorem~\ref{partial}(i) depends on \texttt{steps.py}. Theorem~\ref{small} depends on \texttt{order4.py} and \texttt{order35.py}, and its last statement is checked again by \texttt{order8.py}. These programs use exact integer arithmetic. For order four a second program checks each box again in exact arithmetic, with the same choices of $\kappa,a,b$. For orders three, four and five another program with its own choices repeats the subdivision in floating point. The program \texttt{tests.py} tests formulas and lemmas of the text on small examples. Everything is at \url{https://github.com/macklpgr/ghz-parity-rate}.

\section*{Contributions and use of AI}

The mathematics was found and written by AI systems run by Mack Grenfell. GPT-6.3 Astra, working in Codex, found the results and their proofs, wrote the exact programs and the Lean proofs. (The author Astra of \cite{Astra} is a separate project.) Claude Opus 5.6 re-derived the arguments, brought the proofs of Theorems~\ref{two} and~\ref{field} into the common form of Section~\ref{weights}, and wrote this text, the floating-point program and the tests. The Lean files use an entropy module from the C3bRecord project \cite{C3b} and adapt an argument from Li's formalization \cite{LiLean}. No person has checked the proofs. The paper has not been peer reviewed.

\begingroup\small\raggedright

\endgroup
\end{document}